\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\mld}{mld}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\divisor}{div}
\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\title{Counterexamples to Shibata's lower semicontinuity conjecture}
\author{Qiyue Tang}
\date{December 7, 2026}
\hypersetup{
  pdftitle={Counterexamples to Shibata's lower semicontinuity conjecture},
  pdfauthor={Qiyue Tang},
  pdfsubject={Minimal log discrepancies in positive characteristic},
  pdfkeywords={minimal log discrepancy, lower semicontinuity, positive characteristic, purely inseparable quotient}
}

\begin{document}
\maketitle
\begin{abstract}
We disprove Shibata's conjecture on the lower semicontinuity of minimal log discrepancies in positive characteristic (2019).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 14B05; Secondary 14E30, 14M25, 13A35.
\par\textbf{Keywords.} minimal log discrepancy, lower semicontinuity,
positive characteristic, purely inseparable quotient.}
\endgroup

\tableofcontents

\section{Introduction}

Minimal log discrepancies measure singularities by taking the infimum of log
discrepancies over divisors with a prescribed center. They occur in Shokurov's
approach to the termination of flips: lower semicontinuity, together with the
ascending chain condition for minimal log discrepancies, yields termination
under the corresponding hypotheses on boundary coefficients
\cite{Shokurov}. The lower semicontinuity problem asks whether singularities,
measured in this way on the closed points of a fixed variety, can become
strictly milder under specialization.

Ambro formulated the closed-point conjecture in 1999
\cite[Conjecture 2.4]{Ambro}. He also related it to the dimension-corrected
specialization inequality and established the low-dimensional and toric
cases \cite[Theorem 0.1 and Proposition 2.5]{Ambro}. His paper works in
characteristic zero. Subsequent results used arc spaces and inversion of
adjunction. Ein--Musta\c{t}\u{a}--Yasuda proved lower semicontinuity for smooth
varieties \cite[Theorem 0.3]{EMY}; Ein--Musta\c{t}\u{a} extended it to normal local
complete intersections \cite[Theorem 1.2]{EM}. Nakamura proved a
semicontinuity theorem using crepant resolutions by smooth
Deligne--Mumford stacks, obtaining the result for quotient singularities
in characteristic zero \cite[Theorem 1.2 and Corollary 1.3]{Nakamura}.
Nakamura--Shibata subsequently proved the characteristic-zero
hyperquotient case \cite[Theorem 1.3]{NSHyper}.

In positive characteristic, Ishii--Reguera developed the jet-space theory
of Mather--Jacobian discrepancies and proved its inversion-of-adjunction
formula over an algebraically closed field of arbitrary characteristic
\cite[Theorems 3.18 and 3.23]{IR}. For normal local complete intersections,
Mather--Jacobian discrepancies agree with ordinary discrepancies
\cite[Remark 2.5]{IR}. For general normal varieties, the two constructions
give different invariants. Shibata's 2019 preprint, published in 2022,
formulated the lower semicontinuity conjecture for ordinary minimal log
discrepancies in arbitrary characteristic
\cite[Conjecture 1.2]{Shibata}. It also proved lower semicontinuity on
smooth varieties for an ideal with exponent strictly below its log
canonical threshold \cite[Theorems 1.3 and 4.5]{Shibata}.

Here is the case of Shibata's conjecture used in this paper.
For a normal \(\Q\)-Gorenstein variety \(X\), let \(X_{\mathrm{cl}}\)
denote its closed points with their induced Zariski topology.

\begin{conjecture}[{\cite[Conjecture 1.2]{Shibata}}, unit-ideal case]
\label{conj:lsc}
Over an algebraically closed field of arbitrary characteristic, the function
\[
X_{\mathrm{cl}}\longrightarrow\R\cup\{-\infty\},
\qquad x\longmapsto\mld_x(X)
\]
is lower semicontinuous.
\end{conjecture}

The full conjecture allows a nonzero coherent ideal \(\mathfrak a\) and a
real exponent \(c\geq0\). Conjecture~\ref{conj:lsc} is obtained by taking
\(\mathfrak a=\OO_X\) and \(c=0\).
For a normal variety \(X\), write \(\omega_X\) for its reflexive
canonical sheaf and \(\Cl(X)\) for its Weil divisor class group.

\begin{theorem}\label{thm:main}
Let \(k\) be an algebraically closed field of characteristic \(p>0\), and
let \(n>p\) be an integer. Put
\[
A=k[x_1,\ldots,x_n,t],\qquad
D=\sum_{i=1}^n x_i(x_i+t)\frac{\partial}{\partial x_i},\qquad
B=\ker(D:A\longrightarrow A),\qquad Y=\Spec B.
\]
Then \(Y\) is a normal \(\Q\)-factorial terminal variety of dimension
\(n+1\), and \(p\Cl(Y)=0\).
Restriction to \(x_1=\cdots=x_n=0\) defines a closed immersion
\(C=\A^1_k\hookrightarrow Y\). If \(c_a\in C\) is the point with
coordinate \(t=a\), and \(o=c_0\), then
\begin{equation}\label{eq:main-values}
\mld_{c_a}(Y)=1+\frac np\quad(a\ne0),
\qquad
\mld_o(Y)=\frac{2n}{p}.
\end{equation}
Consequently \(x\mapsto\mld_x(Y)\) is not lower semicontinuous.
\end{theorem}

For \(n=p+1\), the theorem gives a counterexample in dimension \(p+2\),
with values \(2+1/p\) and \(2+2/p\). The canonical divisor can also be
Cartier.

\begin{corollary}\label{cor:cartier}
In characteristic two, the variety in Theorem~\ref{thm:main} with \(n=4\)
has dimension five, \(\omega_Y\simeq\OO_Y\), and
\(\depth\OO_{Y,o}=3\). Its minimal log discrepancy is \(3\) at every
closed point of \(C\setminus\{o\}\) and \(4\) at \(o\).
\end{corollary}

The construction uses height-one purely inseparable quotients. Posva
developed the discrepancy comparison for quotients by \(1\)-foliations
\cite{PosvaFoliations} and used quadratic derivations to construct
pathological canonical and terminal singularities
\cite[Sections 3 and 4]{PosvaPathological}. His examples include the
derivation \(\sum x_i^2\partial_{x_i}\) and families of
purely inseparable quotients. The derivation in Theorem~\ref{thm:main} satisfies
\(D^p=t^{p-1}D\): away from \(t=0\) it becomes diagonal of multiplicative
type, while its restriction to \(t=0\) is the quadratic additive
derivation. The quotient of the ordinary blowup of the origin has
explicit diagonal charts. Posva's discrepancy formula on this model,
followed by a lattice calculation, gives the exact values
\eqref{eq:main-values}. Section~\ref{sec:toric} supplies the estimate for
arbitrary divisorial valuations used in that calculation.

Nakamura--Shibata constructed a characteristic-zero
counterexample to precise inversion of adjunction and a failure of
semicontinuity for the discrepancies of fibers in a family
\cite[Example 5.1]{NSPIA}. Their formulation distinguishes that family
problem from lower semicontinuity on a fixed variety
\cite[Conjectures 5.3 and 5.5]{NSPIA}. Both values in
\eqref{eq:main-values} are ordinary minimal log discrepancies of the
fixed variety \(Y\), along its closed curve \(C\).

\section{Discrepancies and toric estimates}\label{sec:toric}

Throughout the proof, varieties are integral separated schemes of finite type over
an algebraically closed field \(k\) of characteristic \(p>0\).
A normal variety is \(\Q\)-Gorenstein if its canonical divisor is
\(\Q\)-Cartier, and is \(\Q\)-factorial if every Weil divisor is
\(\Q\)-Cartier. A divisor over a normal variety \(X\)
means a prime divisor \(G\) on a normal variety with a proper birational
morphism to \(X\). Its valuation \(\ord_G\) is normalized to have value
group \(\Z\), and its center on \(X\) is denoted by \(c_X(G)\).
A divisorial valuation with a center can always be represented on such
a proper model. Choose an affine normal neighborhood of its generic
divisor where the rational map to \(X\) is defined, embed that
neighborhood in an affine space, and take the closure of its graph in
\(X\times\mathbb P^m\). Normalization, which is finite for varieties
over \(k\), gives a proper birational model
and preserves that neighborhood and its divisor.

If \(\Delta\) is a rational Weil divisor and \(K_X+\Delta\) is
\(\Q\)-Cartier, define
\[
A_{X,\Delta}(G)
=1+\ord_G\bigl(K_{X'}-\pi^*(K_X+\Delta)\bigr),
\]
where \(\pi:X'\to X\) is a normal model carrying \(G\) and the canonical
divisors are chosen compatibly. Write \(A_X(G)=A_{X,0}(G)\) and
\(a(G;X,\Delta)=A_{X,\Delta}(G)-1\). For a closed point \(x\),
\[
\mld_x(X,\Delta)
=\inf_{c_X(G)=\{x\}} A_{X,\Delta}(G).
\]
In dimension one, a negative value of this infimum is replaced by
\(-\infty\).
We omit the zero boundary in \(a(G;X)\) and \(\mld_x(X)\).
A normal \(\Q\)-Gorenstein variety is terminal when
\(A_X(G)>1\) for every divisor exceptional over \(X\). We also use
sub-pairs, for which the coefficients of \(\Delta\) may be negative.

\begin{lemma}\label{lem:smooth-bound}
Let \(V\) be smooth, let \(w=\ord_G\) be a divisorial valuation with center
on \(V\), and let \(T_1,\ldots,T_r\) be the components through that center
of a simple normal crossings divisor. Then
\begin{equation}\label{eq:smooth-bound}
A_V(G)\geq\sum_{i=1}^r w(T_i).
\end{equation}
If the center has codimension \(c\), then \(A_V(G)\geq c\).
\end{lemma}

\begin{proof}
Choose local equations \(z_1,\ldots,z_r\) for the indicated components
and complete their differentials to a local basis
\(dz_1,\ldots,dz_d\) of \(\Omega^1_{V/k}\), where \(d=\dim V\).
On a normal model carrying \(G\), the generic point of \(G\) is regular
and hence smooth over the perfect field \(k\). After shrinking there,
the rational map to \(V\) is a morphism. Write
\(z_i=\pi^{m_i}u_i\), where \(\pi\) is a uniformizer along \(G\),
\(m_i=w(T_i)>0\), and \(u_i\) is a unit. Thus
\[
dz_i=\pi^{m_i}\left(du_i+m_i u_i\frac{d\pi}{\pi}\right).
\]
In a nonzero term of a wedge product, \(d\pi/\pi\) occurs at most once.
The remaining local functions pull back to regular functions. Therefore
\[
\ord_G(dz_1\wedge\cdots\wedge dz_d)
\geq \sum_{i=1}^r m_i-1,
\]
which proves \eqref{eq:smooth-bound}. If \(p\mid m_i\), the corresponding
coefficient vanishes and the order can only increase.

For the second assertion, the reduced center is smooth at its generic
point, since \(k\) is perfect. Choose \(c\) parameters cutting it out
there and complete their differentials to a basis. Each parameter has
positive integral valuation. The same calculation gives
\(A_V(G)\geq c\).
\end{proof}

We record the toric consequence with the center conditions that will be
needed. Let \(N\) be a lattice, \(M=\Hom(N,\Z)\), and
\(\sigma\subset N_\R=N\otimes_\Z\R\) a full-dimensional, strongly convex,
rational polyhedral cone. Its dual cone is
\(\sigma^\vee=\{u\in M_\R:\langle u,v\rangle\geq0\text{ for all }v\in\sigma\}\),
where \(M_\R=M\otimes_\Z\R\). The affine toric variety is
\[
X_\sigma=\Spec k[\sigma^\vee\cap M].
\]
For \(u\in M\), write \(\chi^u\) for the corresponding rational
character. A primitive lattice vector generates its ray without a
positive integral factor greater than one.

\begin{lemma}\label{lem:toric-bound}
Let \(\Delta\) be a torus-invariant rational divisor on \(X_\sigma\),
and suppose \(K_{X_\sigma}+\Delta\) is \(\Q\)-Cartier. Let
\(L:N_\R\to\R\) be the rational linear function whose value at each
primitive ray generator is one minus the coefficient of \(\Delta\) at
the corresponding prime divisor. For every divisorial valuation \(w\)
centered on \(X_\sigma\), there is a vector \(v\in N\cap\sigma\) such that
\begin{equation}\label{eq:toric-bound}
w(\chi^u)=\langle u,v\rangle\quad(u\in M),\qquad
A_{X_\sigma,\Delta}(w)\geq L(v).
\end{equation}
For each primitive nonzero \(v\in N\cap\sigma\), the toric divisor
extracted by its ray has log discrepancy \(L(v)\).
These statements remain valid after restriction to an open subset,
provided the divisor in the last assertion has a center in that subset.
\end{lemma}

\begin{proof}
Take a regular subdivision of \(\sigma\), and let
\(\pi:V\to X_\sigma\) be the resulting proper smooth toric modification.
For the simplicial cones used below, define the multiplicity of a
full-dimensional simplicial cone to be the index of the lattice spanned
by its primitive generators. In a nonsmooth cone choose a nonsmooth
face minimal for inclusion. Its half-open fundamental parallelepiped
contains a nonzero lattice point. All coefficients of this point along
the generators of the face are strictly between zero and one; a zero
coefficient would place a nonzero point in the parallelepiped of a
smooth proper face. Take the primitive vector on its ray and perform a
star subdivision. The determinant formula shows that every new cone
has multiplicity strictly smaller than the cone it replaces. Choosing
the face in a cone of maximal multiplicity decreases the number of
cones of that multiplicity and never increases the maximum.
Iteration yields a regular subdivision. The unchanged support gives
properness. For a general cone, first take a simplicial subdivision.
These are the usual fan constructions of toric geometry
\cite{Fulton}.

Write
\[
K_V+\Delta_V=\pi^*(K_{X_\sigma}+\Delta).
\]
For each ray \(\rho\) of the subdivision, let \(v_\rho\) be its
primitive generator and \(T_\rho\) its toric prime divisor.
The toric canonical divisor formula \(K_V=-\sum_\rho T_\rho\) gives
\(\operatorname{coeff}_{T_\rho}\Delta_V=1-L(v_\rho)\).
The toric boundary is a simple normal crossings divisor.
Properness gives a center of \(w\) on \(V\). Put
\[
m_\rho=w(T_\rho),\qquad v=\sum_\rho m_\rho v_\rho,
\]
where components not containing the center have \(m_\rho=0\).
The divisor of a character is
\(\divisor(\chi^u)=\sum_\rho\langle u,v_\rho\rangle T_\rho\);
after removing these factors its local equation is a unit.
This proves the first identity in \eqref{eq:toric-bound}.
Lemma~\ref{lem:smooth-bound} gives
\[
\begin{aligned}
A_{X_\sigma,\Delta}(w)
&=A_V(w)-\sum_\rho (1-L(v_\rho))m_\rho\\
&\geq\sum_\rho m_\rho L(v_\rho)=L(v).
\end{aligned}
\]
The equality for a toric prime divisor follows from the same canonical
divisor formula after adjoining its ray. Restricting the proper
modification to an open subset preserves the argument.

A local ray extraction also gives a divisor on a
proper model over any ambient variety containing that open subset.
A star subdivision is projective. Embed its model over an open
\(U\subset X\) into \(U\times\mathbb P^m\), take the closure in
\(X\times\mathbb P^m\), and normalize. This is a proper birational model
of \(X\), and over \(U\) it recovers the normal extracted model.
Thus it contains the prescribed divisor.
\end{proof}

\begin{lemma}\label{lem:diagonal}
Let
\[
\delta=\sum_{i=0}^{d-1} b_i z_i\frac{\partial}{\partial z_i}
\quad\text{on } k[z_0,\ldots,z_{d-1}],
\]
where the integers \(b_i\) have at least one nonzero residue modulo \(p\).
Its invariant ring is the affine toric ring for the positive orthant in
\[
N_b=\Z^d+\frac1p(b_0,\ldots,b_{d-1})\Z.
\]
If at least two \(b_i\) are nonzero modulo \(p\), all coordinate ray
generators \(e_i\), the standard coordinate vectors, are primitive.
In that case the discrepancy function
for the zero boundary is \(L(v)=\sum_i v_i\).
\end{lemma}

\begin{proof}
Each monomial \(z_0^{a_0}\cdots z_{d-1}^{a_{d-1}}\) is an eigenvector
with eigenvalue \(\sum_i b_i a_i\) in \(k\). The invariant monomials are
therefore precisely the nonnegative elements of
\[
M_b=\left\{a\in\Z^d:\sum_i b_i a_i\equiv0\pmod p\right\}.
\]
Its dual lattice is \(N_b\): this lattice pairs integrally with \(M_b\),
contains \(\Z^d\), and has the required index \(p\).
In a nonzero class of \(N_b/\Z^d\), each coordinate whose weight is
nonzero modulo \(p\) is nonintegral. With at least two such coordinates,
no nonintegral lattice point lies on a coordinate ray. Thus the \(e_i\)
are primitive. The canonical divisor is minus the sum of the coordinate
prime divisors, giving the stated \(L\).
\end{proof}

\section{The invariant ring}\label{sec:quotient}

Fix \(p>0\), \(n>p\), and the notation in Theorem~\ref{thm:main}.
Put \(W=\Spec A\).

\begin{proposition}\label{prop:ring}
The ring \(B\) is a normal finitely generated \(k\)-domain of dimension
\(n+1\). The inclusion \(B\subset A\) defines a finite universal
homeomorphism \(q:W\to Y\) of degree \(p\). Moreover
\[
D^p=t^{p-1}D,\qquad p\Cl(Y)=0.
\]
The rank-one subsheaf \(\cF=\OO_W D\) of the tangent sheaf \(T_W\) is saturated, and
its canonical line bundle \(\OO_W(K_\cF)=(\det\cF)^\vee\) is trivial.
Here \(K_\cF\) denotes a divisor representing that line bundle.
\end{proposition}

\begin{proof}
Since \(k\) is perfect, \(A^p=k[x_1^p,\ldots,x_n^p,t^p]\).
The ring \(A\) is finite free over \(A^p\), and \(D\) is \(A^p\)-linear.
Its kernel \(B\) is consequently a finite \(A^p\)-module.
The same generators show that \(A\) is finite over \(B\).
Every element of \(A\) has its \(p\)-th power in \(B\). A prime \(Q\) of \(A\)
above a prime \(P\) of \(B\) is determined by
\(a\in Q\) if and only if \(a^p\in P\); the residue extensions are
purely inseparable. Thus \(q\) is finite, surjective, and radicial,
hence a universal homeomorphism. In particular it preserves dimensions
and chains of primes.

If \(z\in\Frac B\) is integral over \(B\), its monic equation also makes
it integral over \(A\). Since \(A\) is normal, \(z\in A\), and \(Dz=0\)
gives \(z\in B\). This proves normality.
We will also use
\begin{equation}\label{eq:constants}
\Frac B=(\Frac A)^D.
\end{equation}
Indeed, if \(f=a/b\in\Frac A\) and \(Df=0\), then
\(bD(a)-aD(b)=0\), so
\[
D(ab^{p-1})=b^{p-2}\bigl(bD(a)-aD(b)\bigr)=0.
\]
The identity \(f=(ab^{p-1})/b^p\) proves \eqref{eq:constants}.

In the rational function field put \(y_i=x_i/(x_i+t)\). Then
\[
x_i=\frac{t y_i}{1-y_i},\qquad D(y_i)=t y_i,\qquad D(t)=0.
\]
Let
\[
F=k\left(t,y_1^p,\frac{y_2}{y_1},\ldots,\frac{y_n}{y_1}\right).
\]
The functions \(t,y_1,y_2/y_1,\ldots,y_n/y_1\) are algebraically
independent rational coordinates on \(W\).
The elements \(1,y_1,\ldots,y_1^{p-1}\) form a basis of \(\Frac A\)
over \(F\), and \(D/t\) acts on them with eigenvalues
\(0,1,\ldots,p-1\). Thus \(F=(\Frac A)^D=\Frac B\) and the degree is
\(p\). This diagonal calculation also gives \(D^p=t^{p-1}D\) on the
function field and hence on \(A\).

The common zero set of the coefficients \(x_i(x_i+t)\) is the union of
the \(2^n\) lines on which each \(x_i\) is \(0\) or \(-t\).
Its codimension is \(n\), so the coefficients have no common
irreducible factor. If \(h\in\Frac A\) and \(hD\) has polynomial
coefficients, every prime factor of a reduced denominator of \(h\)
would divide all these coefficients. Hence \(h\in A\).
This proves saturation. The free generator \(D\) trivializes
\(\cF\), and its dual determinant trivializes \(\OO_W(K_\cF)\).
For local functions \(f,g\),
\([fD,gD]=(fD(g)-gD(f))D\), so \(\cF\) is closed under Lie brackets.
The derivations of \(\Frac A\) annihilating \(F=\Frac B\) form the
one-dimensional \(\Frac A\)-space generated by \(D\), since
\(\Frac A=F(y_1)\). In characteristic \(p\), the Leibniz rule makes
\((fD)^p\) a derivation: the intermediate binomial coefficients vanish.
It is regular wherever \(fD\) is regular and annihilates \(F\).
Saturation therefore places it in \(\cF\). Thus \(\cF\) is also closed
under \(p\)-th iteration, and is a \(1\)-foliation.

Let \(P\) be a prime Weil divisor of \(Y\). Its unique inverse-image
prime \(Q\) has height one and is defined by an irreducible polynomial
\(h\in A\). Let \(e\) be the ramification index of the corresponding
discrete valuation rings. Since \(h^p\in B\), and it vanishes only
along \(Q\) upstairs,
\[
p=e\,\ord_P(h^p),\qquad
\divisor_Y(h^p)=\frac pe\,P.
\]
Thus \(e\) is \(1\) or \(p\), and \(pP\) is principal. Applying this to
each component of a Weil divisor proves \(p\Cl(Y)=0\).
In particular \(Y\) is \(\Q\)-factorial and \(pK_Y\) is principal.
\end{proof}

The restriction homomorphism \(B\to k[t]\), obtained by setting all
\(x_i=0\), is surjective because \(t\in B\). It therefore defines the
closed curve \(C\simeq\A^1_k\) in the theorem. The point \(o\) is the
image of the origin of \(W\).

\section{The quotient of the blowup}\label{sec:model}

Let \(b:W'\to W\) be the blowup of the origin, and let \(E\simeq\mathbb P^n_k\)
be its exceptional divisor. We construct a quotient diagram
\[
\begin{array}{ccc}
W'&\xrightarrow{\ q'\ }&Z\\
{\scriptstyle b}\downarrow&&\downarrow{\scriptstyle f}\\
W&\xrightarrow{\ q\ }&Y .
\end{array}
\]

\subsection{The invariant Rees algebra}

Put \(\mathfrak m=(x_1,\ldots,x_n,t)\) and
\[
R=\bigoplus_{d\geq0}\mathfrak m^d T^d\subset A[T].
\]
Extend \(D\) by \(D(T)=0\). Since \(D(\mathfrak m)\subset\mathfrak m^2\),
the graded ring \(R\) is \(D\)-stable. Set
\[
S=\ker(D:R\to R)
 =\bigoplus_{d\geq0}(\mathfrak m^d\cap B)T^d,\qquad Z=\Proj S.
\]

\begin{proposition}\label{prop:model}
The scheme \(Z\) is normal, \(q':W'=\Proj R\to Z\) is a finite universal
homeomorphism, and \(f:Z\to Y\) is projective and birational.
The scheme \(W'\) is the normalization of \(Z\) in \(k(W)\).
The morphism \(f\) is an isomorphism outside \(o\), and
\[
f^{-1}(o)_{\mathrm{red}}=H:=q'(E)
\]
is a single prime divisor.
\end{proposition}

\begin{proof}
A finitely generated \(k\)-algebra is finite over its subring of \(p\)-th
powers: if it is generated by \(a_1,\ldots,a_m\), the monomials with
exponents less than \(p\) generate it over that subring. Thus \(R\) is
finite over the noetherian ring \(R^p\). Since \(R^p\subset S\subset R\),
the ring \(S\) is a finite \(R^p\)-module, and \(R\) is finite over \(S\).
In particular \(S\) is a finitely generated positively graded \(B\)-algebra
with \(S_0=B\).

The standard opens defined by
\[
(tT)^p,\ (x_1T)^p,\ldots,(x_nT)^p
\]
cover \(\Proj S\). Indeed, for a homogeneous \(s\in S_d\), \(d>0\), write
\[
s=\sum_{\alpha_0+\cdots+\alpha_n=d}
a_\alpha (tT)^{\alpha_0}\prod_{i=1}^n(x_iT)^{\alpha_i},
\qquad a_\alpha\in A.
\]
Taking \(p\)-th powers shows
\[
s^p\in\bigl((tT)^p,(x_1T)^p,\ldots,(x_nT)^p\bigr)S,
\]
since \(a_\alpha^p\in B\). Thus the radical of this ideal contains every
positive-degree homogeneous element of \(S\).

For any one of these invariant homogeneous elements \(h\), taking the
kernel commutes with localization and with passage to the degree-zero
part. Write \(S_{(h)}=(S[h^{-1}])_0\) and
\(R_{(h)}=(R[h^{-1}])_0\). Then
\begin{equation}\label{eq:chart-kernel}
S_{(h)}=\ker\bigl(D:R_{(h)}\to R_{(h)}\bigr).
\end{equation}
Here a fraction \(r/h^m\) is killed precisely when \(D(r)=0\), because
the rings are domains. The rings \(R_{(h)}\) are the usual polynomial
chart rings of the blowup; replacing a degree-one generator by its
\(p\)-th power does not change its standard Proj open.
Every element of \(R_{(h)}\) has its \(p\)-th power in \(S_{(h)}\).
These chart maps are finite universal homeomorphisms and glue to \(q'\).
The normality argument of Proposition~\ref{prop:ring} proves that
each kernel \(S_{(h)}\) is normal.

Each \(R_{(h)}\) is the integral closure of \(S_{(h)}\) in \(k(W)\):
it is integral over \(S_{(h)}\), and an element of \(k(W)\) integral
over \(S_{(h)}\) is integral over the normal ring \(R_{(h)}\), hence
belongs to it. This proves the normalization assertion.

A sufficiently divisible Veronese subalgebra of a finitely generated
positively graded \(B\)-algebra is generated in degree one.
Its Proj is unchanged, and its degree-one generators give a closed
immersion into a projective space over \(B\). Therefore \(f\) is
projective.
The opens \(\{t\ne0\}\) and \(\{x_i^p\ne0\}\), \(1\leq i\leq n\), cover
\(Y\setminus\{o\}\). On their inverse images \(\mathfrak m\) is the unit
ideal, so the localized Rees ring is \(A[T]\) after the corresponding
localization, and its invariant ring is \(B[T]\) after localization.
Their Proj maps are isomorphisms. This proves that \(f\) is an isomorphism
outside \(o\), and in particular birational.
Finally, the two universal homeomorphisms in the diagram identify the
inverse image of the reduced fiber of \(f\) with \(E\). Thus that fiber
is the single prime divisor \(H=q'(E)\).
\end{proof}

\subsection{Diagonal charts}

Let \(\cF'\) be the saturated transform of \(\cF\) on \(W'\).
The following coordinate changes describe its quotient on a cover of
all of \(W'\). Dividing a derivation by a nonzero factor does not change
its kernel.

On the \(t\)-chart put \(u_i=x_i/t\). The induced derivation is
\begin{equation}\label{eq:t-generator}
D=t\psi_t,\qquad
\psi_t=\sum_{i=1}^n u_i(u_i+1)\frac{\partial}{\partial u_i},
\qquad \psi_t(t)=0 .
\end{equation}
For each \(i\), the two opens \(u_i+1\ne0\) and \(u_i\ne0\) cover the
coordinate line. The following table gives the coordinates, inverses,
and weights.
\[
\begin{array}{c|c|c|c}
\text{open}&z_i&u_i&\psi_t(z_i)\\ \hline
u_i+1\ne0&u_i/(u_i+1)&z_i/(1-z_i)&z_i\\
u_i\ne0&(u_i+1)/u_i&1/(z_i-1)&-z_i
\end{array}
\]
Each target open has \(z_i\ne1\). Hence these charts have diagonal
weights
\begin{equation}\label{eq:type-a}
(0,\epsilon_1,\ldots,\epsilon_n),\qquad
\epsilon_i\in\{1,-1\},
\end{equation}
on the coordinates \(t,z_1,\ldots,z_n\), and \(E=(t=0)\).

On the \(x_1\)-chart put \(s=x_1\), \(v=t/x_1\), and
\(u_i=x_i/x_1\) for \(2\leq i\leq n\). Direct differentiation gives
\begin{equation}\label{eq:x-generator}
D=s\psi,\qquad
\psi=s(1+v)\frac{\partial}{\partial s}
-v(1+v)\frac{\partial}{\partial v}
+\sum_{i=2}^n u_i(u_i-1)\frac{\partial}{\partial u_i}.
\end{equation}
On \(1+v\ne0\), set
\[
z_0=s(1+v),\qquad z_1=\frac{v}{1+v}.
\]
Then
\[
v=\frac{z_1}{1-z_1},\qquad s=z_0(1-z_1),\qquad
\psi(z_0)=z_0,\qquad \psi(z_1)=-z_1.
\]
For \(i\geq2\), use the two covering opens in the next table.
\[
\begin{array}{c|c|c|c}
\text{open}&z_i&u_i&\psi(z_i)\\ \hline
u_i-1\ne0&u_i/(u_i-1)&z_i/(z_i-1)&-z_i\\
u_i\ne0&(u_i-1)/u_i&1/(1-z_i)&z_i
\end{array}
\]
The resulting weights are
\begin{equation}\label{eq:type-b}
(1,-1,\epsilon_2,\ldots,\epsilon_n),\qquad
\epsilon_i\in\{1,-1\},
\end{equation}
on \(z_0,z_1,\ldots,z_n\), and \(E=(z_0=0)\).
The target restrictions are \(z_i\ne1\) for \(1\leq i\leq n\).
The omitted locus \(v=-1\) lies in the \(t\)-chart, because the overlap
with that chart is defined by \(v\ne0\). This is a condition on the
direction coordinate of the blowup, so it also holds on \(E\).
Permuting \(x_1\) with \(x_j\) covers the other blowup charts.

All these changes are algebraic coordinate isomorphisms on the
specified opens. Every denominator \(g\) has invariant \(p\)-th power,
and localization at \(g\) equals localization at \(g^p\).
Thus the opens descend to quotient opens by \eqref{eq:chart-kernel}.
Lemma~\ref{lem:diagonal} identifies them with open subsets of affine
toric varieties for the weights \eqref{eq:type-a} and
\eqref{eq:type-b}. Each displayed \(\psi\) is saturated: its
coefficients have no common irreducible factor. Consequently
\eqref{eq:t-generator} and \eqref{eq:x-generator} remove exactly one
exceptional factor from \(D\). With compatible rational generators,
this gives
\begin{equation}\label{eq:fol-discrepancy}
\cF'=b^*\cF\otimes\OO_{W'}(E),\qquad
K_{\cF'}=b^*K_\cF-E.
\end{equation}

\subsection{The canonical coefficient}

We use the quotient discrepancy formula in
\cite[Proposition 2.9 and Theorem 2.10(3)]{PosvaPathological}.
In a normalization diagram as above, for a prime divisor \(E\) upstairs
and its image \(H\), it states
\begin{equation}\label{eq:posva}
e\,a(H;Y)=a(E;W)+(p-1)a(E;\cF),
\end{equation}
where \(e\) is the ramification index and \(a(E;\cF)\) is the coefficient
of \(E\) in \(K_{\cF'}-b^*K_\cF\).
The formula compares ordinary discrepancies. It comes from the
height-one canonical adjunction formula
\[
q^*K_Y=K_W+(p-1)K_\cF
\]
and its counterpart on the normalization, with compatible canonical
divisors. The coefficient of the pullback of \(H\) is multiplied by \(e\).
Proposition~\ref{prop:model} verifies the normalization diagram needed
for this comparison.

Here \(\ord_E(t)=1\) and \(t\in k(Y)\). The restricted valuation on
\(k(Y)\) therefore already has value group containing \(1\). Thus
\[
e=1,\qquad (q')^*H=E.
\]
The blowup of a smooth point in dimension \(n+1\) has
\(a(E;W)=n\). This follows, for example, by substituting
\(x_i=t u_i\) into
\(dx_1\wedge\cdots\wedge dx_n\wedge dt\), which acquires a factor
\(t^n\). By \eqref{eq:fol-discrepancy}, \(a(E;\cF)=-1\).
Equation~\eqref{eq:posva} now gives
\begin{equation}\label{eq:H-discrepancy}
a(H;Y)=n-p+1,\qquad A_Y(H)=n-p+2 .
\end{equation}

Choose \(K_Z\) and \(K_Y\) from the same rational top form on their common
function field. Since \(f\) is an isomorphism away from \(H\), their
relative difference is supported on \(H\); its coefficient is
\eqref{eq:H-discrepancy}. Hence
\begin{equation}\label{eq:crepant}
K_Z-(n-p+1)H=f^*K_Y.
\end{equation}
The divisor \(H\) is \(\Q\)-Cartier. On a chart of type
\eqref{eq:type-a} its equation is \(t=0\). On a chart of type
\eqref{eq:type-b}, the coordinate ray is primitive and
\[
\divisor(z_0^p)=pH.
\]
In particular \eqref{eq:crepant} is a crepant equality for the toric
sub-pair \((Z,-(n-p+1)H)\) on every displayed chart.

\section{The minimal log discrepancies}\label{sec:values}

\subsection{The punctured curve}

Fix \(a\in k^\times\). Near the point of \(W\) above \(c_a\), the
functions \(t\) and \(x_i+t\) are units. Set
\[
\tau=t-a,\qquad y_i=\frac{x_i}{x_i+t}.
\]
Their inverse expressions are \(t=\tau+a\) and
\(x_i=(\tau+a)y_i/(1-y_i)\). The derivation \(D/t\) kills \(\tau\)
and has weight \(1\) on every \(y_i\). The point \(c_a\) is therefore
the origin in an open subset of the toric variety with lattice
\[
N=\Z\oplus\left(\Z^n+\frac1p(1,\ldots,1)\Z\right)
\]
and discrepancy function
\[
L(v)=v_\tau+\sum_{i=1}^n v_i.
\]
The open restrictions \(\tau+a\ne0\), \(y_i\ne1\) contain this origin.

Let \(G\) be any divisor with center \(c_a\). The invariant functions
\(\tau\) and \(y_i^p\) all have positive order along \(G\).
Lemma~\ref{lem:toric-bound} supplies a vector with
\[
v_\tau\geq1,\qquad v_i>0\quad(1\leq i\leq n).
\]
In the integral class, \(\sum_i v_i\geq n\). In a nonzero class
\(j\in\{1,\ldots,p-1\}\), each \(v_i\geq j/p\), so
\(\sum_i v_i\geq nj/p\geq n/p\). It follows that
\[
A_Y(G)\geq1+\frac np.
\]
The vector
\[
v=\left(1,\frac1p,\ldots,\frac1p\right)
\]
is primitive, since its first coordinate is \(1\) in the integral
direct summand. Its ray defines a divisor centered at the toric
origin, inside the stated open, and its log discrepancy is \(1+n/p\).
Thus
\begin{equation}\label{eq:generic-mld}
\mld_{c_a}(Y)=1+\frac np.
\end{equation}

\subsection{The origin}

Set
\[
\alpha=n-p+2.
\]
Let \(G\) be any divisor with center \(o\) on \(Y\). Properness of \(f\)
gives a center on \(Z\), contained in \(H\). Choose one of the diagonal
charts containing the generic point of this center.
By \eqref{eq:crepant}, its log discrepancy is that of the corresponding
toric sub-pair.

On a chart of type \eqref{eq:type-a}, the lattice and function are
\[
N=\Z\oplus\left(\Z^n+
\frac1p(\epsilon_1,\ldots,\epsilon_n)\Z\right),\qquad
L(v)=\alpha v_t+\sum_{i=1}^n v_i.
\]
Since \(H=(t=0)\), the vector in Lemma~\ref{lem:toric-bound} has
\(v_t=w(t)>0\), where \(w=\ord_G\). The coordinate \(v_t\) is integral,
so
\begin{equation}\label{eq:type-a-bound}
A_Y(G)\geq L(v)\geq\alpha.
\end{equation}

On a chart of type \eqref{eq:type-b}, we have
\begin{equation}\label{eq:type-b-functional}
N=\Z^{n+1}+
\frac1p(1,-1,\epsilon_2,\ldots,\epsilon_n)\Z,\qquad
L(v)=\alpha v_0+\sum_{i=1}^n v_i .
\end{equation}
All coordinate rays are primitive by Lemma~\ref{lem:diagonal}.
Since \(\divisor(z_0^p)=pH\), the center condition implies
\(w(z_0^p)>0\), or \(v_0>0\). The remaining coordinates satisfy
\(v_i\geq0\).

In the integral lattice class the minimum is \(\alpha\), attained at
\(e_0\). In a nonzero class \(j\in\{1,\ldots,p-1\}\), every coordinate
is nonintegral and positive. Let \(r\) be the number of \(+1\) weights
in \eqref{eq:type-b-functional}, including the first weight.
The second weight is \(-1\), so \(1\leq r\leq n\).
The smallest nonnegative coordinates in the class are \(j/p\) at a
positive weight and \((p-j)/p\) at a negative weight.
All coefficients of \(L\) are positive. Thus the class minimum is
\begin{align}
L_{r,j}
&=(\alpha+r-1)\frac jp+(n+1-r)\frac{p-j}{p}\notag\\
&=n+1-r+\frac{(2r-p)j}{p}.
\label{eq:class-minimum}
\end{align}
This is affine in \(j\). At its two endpoints,
\[
L_{r,1}=n-r+\frac{2r}{p}\geq\frac{2n}{p},
\qquad
L_{r,p-1}=\alpha+\frac{r(p-2)}p\geq\alpha.
\]
The first inequality uses \(r\leq n\) and \(p\geq2\). Finally,
\begin{equation}\label{eq:alpha-bound}
\alpha-\frac{2n}{p}=\frac{(p-2)(n-p)}p\geq0.
\end{equation}
The integral class and every nonzero class therefore give
\(L(v)\geq2n/p\). Together with \eqref{eq:type-a-bound}, this proves
\[
A_Y(G)\geq\frac{2n}{p}
\]
for every divisor centered at \(o\).

To attain the bound, take the \(x_1\)-chart and choose
\(\epsilon_i=1\) for all \(i\geq2\). Its coordinate origin lies over
the direction
\[
[x_1:\cdots:x_n:t]=[1:\cdots:1:0]\in E.
\]
All restrictions \(z_i\ne1\) hold there. The vector
\[
v_*=\frac1p(1,p-1,1,\ldots,1)
\]
belongs to the lattice and is interior to its positive cone.
It is primitive: every first coordinate of the lattice lies in
\(p^{-1}\Z\), and \(v_*\) has the least possible positive first
coordinate. Its ray extracts a divisor with center at that chart
origin and log discrepancy
\[
L(v_*)=\frac{\alpha+(p-1)+(n-1)}p=\frac{2n}{p}.
\]
Its center on \(Y\) is \(o\). We conclude that
\begin{equation}\label{eq:special-mld}
\mld_o(Y)=\frac{2n}{p}.
\end{equation}

\subsection{Terminality and lower semicontinuity}

We first prove terminality on the whole variety.
For any signs \(\epsilon_i\in\{1,-1\}\), consider the diagonal quotient
with lattice
\[
\Z\oplus\left(\Z^n+\frac1p(\epsilon_1,\ldots,\epsilon_n)\Z\right).
\]
Its cone is the positive orthant, and its discrepancy function is the
sum of the coordinates. A primitive lattice vector on a new ray has
coordinate sum greater than \(1\). Indeed, an integral such vector has
at least two positive coordinates and sum at least \(2\); in a
nonintegral class all \(n\) active coordinates are at least \(1/p\), so
their sum is at least \(n/p>1\).

On a regular toric subdivision \(\pi:V\to X\) of this quotient,
every exceptional prime therefore has positive ordinary discrepancy:
\[
K_V=\pi^*K_X+\sum_j b_j T_j,\qquad b_j>0.
\]
For an arbitrary exceptional divisor \(G\) over \(X\), if its center
on \(V\) has codimension one, its normalized valuation is that of
one of the exceptional primes \(T_j\), and \(A_X(G)=1+b_j>1\).
If its center has codimension at least two, Lemma~\ref{lem:smooth-bound}
gives
\[
A_X(G)=A_V(G)+\sum_j b_j\ord_G(T_j)\geq2.
\]
Hence these diagonal quotient products are terminal.

On \(t\ne0\), for each \(i\) choose either \(x_i/(x_i+t)\), of weight
\(+1\) for \(D/t\), or \((x_i+t)/x_i\), of weight \(-1\).
The two choices cover because \(x_i\) and \(x_i+t\) cannot both vanish.
Their inverses are the coordinate changes already used above, and
their denominators have invariant \(p\)-th powers. Thus this locus is
covered by open subsets of the terminal products just considered.

On \(t=0\) away from \(o\), choose \(x_1\ne0\), after a permutation of
the indices. The map \(f\) is an isomorphism there. In the \(x_1\)-chart
we have \(v=0\), so \(z_0=x_1(1+v)\) is a unit. The invariant ring of
the corresponding Laurent polynomial chart is
\begin{equation}\label{eq:laurent-smooth}
k\bigl[z_0^{\pm p},\,z_1z_0,\,
z_i z_0^{-\epsilon_i}\ (2\leq i\leq n)\bigr].
\end{equation}
To verify the equality, write an invariant monomial as
\(z_0^{a_0}\prod_{i=1}^n z_i^{a_i}\), where \(a_0\in\Z\),
\(a_i\geq0\), and put \(\epsilon_1=-1\).
The invariance condition is
\(a_0+\sum_i\epsilon_i a_i\equiv0\pmod p\).
Factoring out \(\prod_i(z_i z_0^{-\epsilon_i})^{a_i}\) leaves an
integral power of \(z_0^p\). The displayed generators are algebraically
independent: their exponent vectors are linearly independent, so
distinct monomials in them have distinct Laurent exponent vectors.
Thus \eqref{eq:laurent-smooth} is a Laurent polynomial ring.
The additional chart restrictions only localize it. This proves that
\(\{t=0\}\setminus\{o\}\) is contained in the smooth locus of \(Y\).

An exceptional divisor centered exactly at \(o\) has log discrepancy
at least \(2n/p>2\), by \eqref{eq:special-mld} and its proof.
Every other exceptional divisor is evaluated at the generic point
of its center in \(Y\setminus\{o\}\), which the preceding arguments
cover. Thus \(Y\) is terminal.

Finally,
\[
\frac{2n}{p}-\left(1+\frac np\right)=\frac{n-p}{p}>0.
\]
Choose a real number \(\beta\) strictly between the two values.
The set of closed points where \(\mld_x(Y)>\beta\) contains \(o\) and
meets \(C\) only at \(o\). A singleton is not open in the closed-point
Zariski topology of \(C\simeq\A^1_k\). Hence this strict superlevel set
is not open. This proves the failure of lower semicontinuity and
completes the proof of Theorem~\ref{thm:main}.

\section{The canonical module in characteristic two}\label{sec:canonical}

Assume throughout this section that \(p=2\) and \(n\geq4\) is even.
Write \(\omega_B=\Gamma(Y,\omega_Y)\) for the canonical module of \(B\).
We compute this module, then the depth at \(o\).
Put
\[
u_i=x_i^2,\qquad R_0=k[u_1,\ldots,u_n,t]\subset B.
\]
The squarefree monomials
\[
x_I=\prod_{i\in I}x_i,\qquad I\subset\{1,\ldots,n\},
\]
form an \(R_0\)-basis of \(A\), and \(B\) is finite over \(R_0\).
For this basis define \(R_0\)-linear operators
\[
\delta(x_I)=\sum_{i\in I}u_i x_{I\setminus\{i\}},
\qquad P(x_I)=(|I|\bmod2)x_I.
\]
Then
\begin{equation}\label{eq:char-two-operators}
D=\delta+tP,\qquad
\delta^2=0,\qquad P\delta+\delta P=\delta,\qquad D^2=tD.
\end{equation}
The first identity follows by applying the Leibniz rule to \(x_I\);
the next two follow by pairing the two orders of deleting indices
and by comparing the parities of \(|I|\) and \(|I|-1\).
The last identity follows on expanding \((\delta+tP)^2\), since
\(P^2=P\).

\subsection{A perfect pairing and the canonical module}

\begin{proposition}\label{prop:canonical}
If \(p=2\) and \(n\geq4\) is even, then \(\omega_B\simeq B\).
\end{proposition}

\begin{proof}
Let \(\lambda:A\to R_0\) extract the coefficient of \(x_1\cdots x_n\).
The pairing
\[
A\times A\longrightarrow R_0,\qquad (a,b)\longmapsto\lambda(ab)
\]
is perfect. Indeed, in the squarefree basis its matrix pairs \(x_I\)
with \(x_{I^c}\) and has zero entries elsewhere: a product has full
squarefree support precisely when its two index sets are complementary.
Since \(n\) is even, \(\lambda(Dh)=0\) for every \(h\in A\).
The Leibniz rule therefore gives
\begin{equation}\label{eq:selfadjoint}
\lambda((Da)b)=\lambda(a(Db)).
\end{equation}

Choose the standard volume form on the polynomial ring \(R_0\).
Finite duality identifies the canonical module with
\begin{equation}\label{eq:canonical-dual}
\omega_B=\Hom_{R_0}(B,R_0).
\end{equation}
More explicitly, a dualizing complex is
\(\mathbf R\Hom_{R_0}(B,R_0[n+1])\), and its cohomology in degree
\(-(n+1)\) is the module in \eqref{eq:canonical-dual}
\cite[Tags \href{https://stacks.math.columbia.edu/tag/0AX0}{0AX0}
and \href{https://stacks.math.columbia.edu/tag/0DW3}{0DW3}]{Stacks}.
Since \(B\) is a normal domain, this canonical module is torsion free
of rank one and reflexive; its \(S_2\) property is
\cite[Tag \href{https://stacks.math.columbia.edu/tag/0AWE}{0AWE}]{Stacks}.

We define a \(B\)-linear map
\begin{equation}\label{eq:Phi}
\Phi:B\longrightarrow\omega_B,\qquad
\Phi(a)(b)=\frac{\lambda(ab)}t.
\end{equation}
To see that its values lie in \(R_0\), reduce modulo \(t\).
The image of each element of \(B\) is a \(\delta\)-cycle in
\(A/tA\), since \(D\equiv\delta\pmod t\). The same holds for a product
of two such elements. If \(h\in A/tA\) has top squarefree coefficient
\(c\), then the squarefree degree \(n-1\) part of \(\delta h\) is
\[
\sum_{i=1}^n c u_i x_{\{1,\ldots,n\}\setminus\{i\}}.
\]
No lower squarefree degree contributes to that part. For a cycle,
every \(c u_i=0\), and the coefficient ring \(k[u_1,\ldots,u_n]\)
is a domain. Thus \(c=0\). It follows that \(t\mid\lambda(ab)\), as
required. Multiplication in \(A\) gives the \(B\)-linearity of \(\Phi\),
where \(B\) acts on its dual by
\((a\varphi)(b)=\varphi(ab)\).

After inverting \(t\), the operator \(D/t\) is idempotent by
\eqref{eq:char-two-operators}. Put \(M=\ker(D+t)\). Consequently
\[
A[1/t]=B[1/t]\oplus M[1/t],\qquad
\im D[1/t]=M[1/t].
\]
Self-adjointness \eqref{eq:selfadjoint} identifies \(B[1/t]\)
with the orthogonal complement of \(M[1/t]\).
Under the perfect pairing, the functionals vanishing on the direct
summand \(M[1/t]\) are exactly the dual of \(B[1/t]\).
Restriction therefore gives an isomorphism
\[
B[1/t]\xrightarrow{\ \sim\ }
\Hom_{R_0[1/t]}(B[1/t],R_0[1/t]).
\]
Multiplying by the unit \(1/t\) preserves this assertion, so
\(\Phi[1/t]\) is an isomorphism.

It remains to check height one over \(t=0\). First,
\[
tA\cap B=tB:
\]
if \(ta\in B\), then \(0=D(ta)=tD(a)\), hence \(a\in B\).
Thus \(B/tB\) embeds in the domain \(A/tA\), and \(tB\) is a
height-one prime. It is the only height-one prime containing \(t\).
Set \(R_1=B_{tB}\).
Since \(B^2\subset R_0\), the finite map \(\Spec B\to\Spec R_0\)
is a universal homeomorphism. Its unique prime over \((t)\) is \(tB\).
Therefore \(B\otimes_{R_0}(R_0)_{(t)}=R_1\).
Both \((R_0)_{(t)}\) and \(R_1\) are discrete valuation rings with uniformizer
\(t\). The module \(\Hom_{(R_0)_{(t)}}(R_1,(R_0)_{(t)})\) is a canonical module of the
regular local ring \(R_1\), so it is free of rank one over \(R_1\).
The generically invertible map \(\Phi_{tB}\) consequently has image
\[
t^m\Hom_{(R_0)_{(t)}}(R_1,(R_0)_{(t)})
\quad\text{for some integer }m\geq0.
\]

Let \(h=x_1\cdots x_n\) and \(b=(D+t)h\).
Since \(D(D+t)=0\), we have \(b\in B\). Also
\(\lambda(b)=t\), because \(n\) is even. Hence
\[
\Phi(1)(b)=1.
\]
Every functional in \(t\Hom_{(R_0)_{(t)}}(R_1,(R_0)_{(t)})\) takes its values in
\(t(R_0)_{(t)}\), so this equality forces \(m=0\).
Thus \(\Phi\) is an isomorphism at every height-one prime.
Both its source \(B\) and target \(\omega_B\) are reflexive.
Extension across a codimension-two subset of a normal scheme now gives
\(\Phi:B\simeq\omega_B\)
\cite[Tag \href{https://stacks.math.columbia.edu/tag/0EBJ}{0EBJ}]{Stacks}.
\end{proof}

\subsection{The depth at the origin}

\begin{proposition}\label{prop:depth}
Under the assumptions of this section, \(\depth\OO_{Y,o}=3\).
\end{proposition}

\begin{proof}
Let \(E_\bullet\) be the Koszul complex on \(u_1,\ldots,u_n\) over
\(R_0\). Identify its degree-\(j\) basis with the squarefree monomials
of degree \(j\); its differential is \(\delta\), because signs agree
in characteristic two. Adjoin a basis vector \(\varepsilon_0\) for
the element \(t\). The Koszul complex on the regular sequence
\(t,u_1,\ldots,u_n\) is
\[
K_j=E_j\oplus\varepsilon_0\wedge E_{j-1},
\qquad
d(a+\varepsilon_0\wedge b)=
\delta a+t b+\varepsilon_0\wedge\delta b.
\]
Put \(Z_j=\ker(d:K_j\to K_{j-1})\).

Write \(f=e+o'\in A\) as the sum of its even and odd squarefree-degree
parts, and write \(e_j,o'_j\) for their squarefree-degree \(j\)
components. By \(D=\delta+tP\), the equation \(Df=0\) is equivalent to
\[
\delta o'=0,\qquad \delta e+t o'=0.
\]
For each even \(j\), \(2\leq j\leq n\), these equations say exactly
that the pair \((e_j,o'_{j-1})\) defines a cycle
\(e_j+\varepsilon_0\wedge o'_{j-1}\in Z_j\).
The scalar component \(e_0\) is arbitrary. Since \(n\) is even,
these pairs exhaust all positive even and odd degrees. Hence, as
\(R_0\)-modules,
\begin{equation}\label{eq:koszul-decomposition}
B\simeq R_0\oplus
\bigoplus_{\substack{2\leq j\leq n\\ j\ \mathrm{even}}} Z_j.
\end{equation}

Localize at \(\mathfrak n=(t,u_1,\ldots,u_n)\).
The Koszul complex of this regular sequence is exact in positive
degrees. For \(1\leq j\leq n\) it gives a free resolution
\[
0\longrightarrow K_{n+1}\longrightarrow K_n
\longrightarrow\cdots\longrightarrow K_{j+1}
\longrightarrow Z_j\longrightarrow0.
\]
All differentials between free terms have entries in \(\mathfrak n\),
so the resolution is minimal after localization; its length is
\(n-j\), and its leftmost term is nonzero. The
Auslander--Buchsbaum formula over the regular local ring of dimension
\(n+1\) gives
\[
\depth_{(R_0)_{\mathfrak n}}(Z_j)_{\mathfrak n}
=(n+1)-(n-j)=j+1.
\]
The depth of the direct sum \eqref{eq:koszul-decomposition} is therefore
\(3\), attained by the summand \(Z_2\).

There is a unique point of \(\Spec B\) above \(\mathfrak n\), namely
\(o\). The finite universal homeomorphism gives
\(B\otimes_{R_0}(R_0)_{\mathfrak n}=B_o\), and
\(\sqrt{\mathfrak n B_o}=\mathfrak m_o\), where
\(\mathfrak m_o\) is its maximal ideal.
The \v{C}ech complex on \(t,u_1,\ldots,u_n\) computes local cohomology
with either support. Thus the first nonzero local-cohomology degree,
and hence depth, is unchanged when passing from
\((R_0)_{\mathfrak n}\) to \(B_o\). It follows that
\(\depth B_o=3\).
\end{proof}

Taking \(n=4\) in Propositions~\ref{prop:canonical}
and \ref{prop:depth}, and in Theorem~\ref{thm:main}, proves
Corollary~\ref{cor:cartier}.

\par\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{Ambro}
F.~Ambro, On minimal log discrepancies,
\emph{Math. Res. Lett.} \textbf{6} (1999), 573--580.\newline
\href{https://doi.org/10.4310/MRL.1999.v6.n5.a10}{doi:10.4310/MRL.1999.v6.n5.a10}.

\bibitem{EM}
L.~Ein and M.~Musta\c{t}\u{a},
Inversion of adjunction for local complete intersection varieties,
\emph{Amer. J. Math.} \textbf{126} (2004), 1355--1365.
\href{https://doi.org/10.1353/ajm.2004.0044}{doi:10.1353/ajm.2004.0044}.

\bibitem{EMY}
L.~Ein, M.~Musta\c{t}\u{a}, and T.~Yasuda,
Jet schemes, log discrepancies and inversion of adjunction,
\emph{Invent. Math.} \textbf{153} (2003), 519--535.
\href{https://doi.org/10.1007/s00222-003-0298-3}{doi:10.1007/s00222-003-0298-3}.

\bibitem{Fulton}
W.~Fulton, \emph{Introduction to Toric Varieties},
Annals of Mathematics Studies \textbf{131},
Princeton University Press, Princeton, NJ, 1993.
\href{https://doi.org/10.1515/9781400882526}{doi:10.1515/9781400882526}.

\bibitem{IR}
S.~Ishii and A.~J.~Reguera,
Singularities in arbitrary characteristic via jet schemes,
in \emph{Hodge Theory and \(L^2\)-analysis} (L.~Ji, ed.),
Advanced Lectures in Mathematics \textbf{39},
International Press, Somerville, MA, and Higher Education Press, Beijing,
2017, 419--449.
\href{https://arxiv.org/abs/1510.05210}{arXiv:1510.05210}.

\bibitem{Nakamura}
Y.~Nakamura, On semi-continuity problems for minimal log discrepancies,
\emph{J. reine angew. Math.} \textbf{711} (2016), 167--187.
\href{https://doi.org/10.1515/crelle-2013-0112}{doi:10.1515/crelle-2013-0112}.

\bibitem{NSPIA}
Y.~Nakamura and K.~Shibata,
A counterexample to the PIA conjecture for minimal log discrepancies,
\emph{Duke Math. J.} \textbf{175} (2026), no.~10, 1715--1736.
\href{https://arxiv.org/abs/2404.06164}{arXiv:2404.06164}.

\bibitem{NSHyper}
Y.~Nakamura and K.~Shibata,
A characterization of virtually free actions via arc spaces
and its application to the lower semi-continuity conjecture,
preprint, 2026.
\href{https://arxiv.org/abs/2606.24592}{arXiv:2606.24592}.

\bibitem{PosvaFoliations}
Q.~Posva, On the singularities of quotients by \(1\)-foliations,
\emph{Nagoya Math. J.} \textbf{261} (2026), e6, 1--41.
\href{https://doi.org/10.1017/nmj.2025.10072}{doi:10.1017/nmj.2025.10072}.

\bibitem{PosvaPathological}
Q.~Posva, Pathological MMP singularities as \(\alpha_p\)-quotients,
\emph{Forum Math. Sigma} \textbf{13} (2025), e185.
\href{https://doi.org/10.1017/fms.2025.10129}{doi:10.1017/fms.2025.10129}.

\bibitem{Shibata}
K.~Shibata, Minimal log discrepancies in positive characteristic,
\emph{Comm. Algebra} \textbf{50} (2022), no.~2, 571--582.
\href{https://doi.org/10.1080/00927872.2021.1962898}{doi:10.1080/00927872.2021.1962898}.
Preprint \href{https://arxiv.org/abs/1912.04665}{arXiv:1912.04665}, 2019.

\bibitem{Shokurov}
V.~V.~Shokurov, Letters of a bi-rationalist V:
Mld's and termination of log flips,
\emph{Proc. Steklov Inst. Math.} \textbf{246} (2004), 315--336.
\href{https://www.mathnet.ru/eng/tm165}{MathNet: tm165}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}, 2026.
\url{https://stacks.math.columbia.edu}.

\end{thebibliography}
\end{document}